\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[margin=.92in,top=.88in,bottom=.83in]{geometry}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{liresult}{Lemma}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\FPdim}{FPdim}

\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Tr}{Tr}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Fib}{\mathrm{Fib}}

\numberwithin{equation}{section}
\allowdisplaybreaks
\def\digitgroups#1#2#3#4#5#6#7\stop{\texttt{#1#2#3\,#4#5#6\,#7}}
\newcommand{\digits}[1]{\digitgroups#1\stop}
\definecolor{ink}{RGB}{13,67,115}
\usepackage[colorlinks=true,allcolors=ink,linktoc=page]{hyperref}
\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 4},
 pdfauthor={Jingcheng Dong, Sébastien Palcoux and Arnaud Plessis},
 pdfsubject={AI-assisted. Complete human verification is pending.}}
\title[Grothendieck rings of rank four]{Grothendieck rings of complex fusion categories: rank 4}
\author{Jingcheng Dong}
\address{College of Mathematics and Statistics, and Center for Applied Mathematics of Jiangsu Province, Nanjing University of Information Science and Technology, Nanjing 210044, China}
\email{jcdong@nuist.edu.cn}
\author{S\'ebastien Palcoux}
\address{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}
\email{sebastienpalcoux@gmail.com}
\author{Arnaud Plessis}
\address{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}
\email{plessis@bimsa.cn}
\date{}
\dedicatory{\normalfont\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\subjclass[2020]{Primary 18M20; Secondary 16Z05, 18M15}
\keywords{Fusion category, spherical structure, formal codegree, central induction}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{multicol}
\makeatletter
\newcommand{\compactcontents}{%
  \begingroup
  \small
  \par\medskip\centerline{\normalfont\small\bfseries\contentsname}%
  \setlength{\columnsep}{18pt}%
  \setlength{\multicolsep}{6pt}%
  \renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{2.2em}{}}%
  \begin{multicols}{2}\@input{\jobname.toc}\end{multicols}%
  \if@filesw
    \newwrite\tf@toc
    \immediate\openout\tf@toc=\jobname.toc\relax
  \fi
  \endgroup
}
\makeatother
\begin{document}
\begin{abstract}
We prove that all complex fusion categories of rank four
admit a spherical structure. Exactly fifteen Grothendieck rings
occur, and each admits a unitary realization. A Fourier estimate
in the center of the sphericalization controls two character
tables at once. In degree four this determines the integral
order and the unit trace, which recover the fusion rules.
In lower degrees we combine the estimate with orthogonality
and the first two indicators. The proof requires no enumeration
of candidate rings.
\end{abstract}
\maketitle
\compactcontents

\section{Statement and list}
We classify Grothendieck rings with their simple bases. Throughout,
a fusion category is over $\C$ and has four simple isomorphism
classes unless indicated otherwise. Write $N_{XY}^Z$ for the
multiplicity of $Z$ in $XY$, $N_X$ for multiplication by $X$,
$\mu=\max N_{XY}^Z$ and $G$ for the group of invertible classes.

\begin{theorem}\label{thm:main}
There are exactly fifteen Grothendieck rings in rank four, up
to based isomorphism. Each has a unitary realization. Every
categorification is spherical for some pivotal structure, and
has a pseudo-unitary Galois conjugate with the sole possible
exception described in Theorem~\ref{thm:sphericality}.
The sharp bounds
\[
        \mu\le6,\qquad D=\FPdim(\mathcal C)\le24+12\sqrt3
\]
are both attained only by the near-group ring of type $(C_3,6)$.
\end{theorem}

For a categorifiable ring, two numbers identify the row.
Let $W$ be the sum of the four simples, $a$ the number of
self-dual simples and
\[
       b=\dim_{\C}\operatorname{End}(W^2)
        =\sum_Z\left(\sum_{X,Y}N_{XY}^Z\right)^2.
\]
The pair $(a,b)$ separates all rows of Table~\ref{tab:models}.
In particular nine rings are self-dual and six have a dual pair.

\begin{table}[t]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlccrrlc@{}}
\toprule
 & Unitary realization & $|G|$ & $\mu$ & $a$ & $b$ & $D$& $t_{ijk}$\\
\midrule
1 & $\mathrm{Vec}_{C_2\times C_2}$ &4&1&4&64& $4$ & \digits{0000100000}\\
2 & $\mathrm{Vec}_{C_4}$ &4&1&2&64& $4$ & \digits{0001010000}\\
3 & Tambara--Yamagami on $C_3$ &3&1&2&84& $6$ & \digits{0110001001}\\
4 & $\Fib\boxtimes\mathrm{Vec}_{C_2}$ &2&1&4&104& $5+\sqrt5$ & \digits{0000101010}\\
5 & $\Rep(D_{10})$ &2&1&4&130& $10$ & \digits{0001010110}\\
6 & $\Fib\boxtimes\Fib$ &1&1&4&169& $(15+5\sqrt5)/2$ & \digits{1000111011}\\
7 & $\mathrm{PSU}(2)_6$ &2&1&4&160& $8+4\sqrt2$ & \digits{0000101111}\\
8 & Principal even part of $S'$ &2&1&2&160& $8+4\sqrt2$ & \digits{0001011111}\\
9 & $\mathrm{PSU}(2)_7$ &1&1&4&246& $\delta_7$ & \digits{0011101111}\\
\addlinespace
10 & $\Rep(A_4)$ &3&2&2&112& $12$ & \digits{2110001001}\\
11 & Haagerup even part $\mathcal H_1$ &1&2&4&397& $(39+9\sqrt{13})/2$ & \digits{0011111122}\\
12 & Principal even part of $2D2$ &2&2&4&320& $20+8\sqrt5$ & \digits{0000102222}\\
13 & Near-group $(C_3,3)$ &3&3&2&129& $(21+3\sqrt{21})/2$ & \digits{3110001001}\\
14 & Even part of $E_8$ &1&3&4&329& $\delta_E$ & \digits{1000111123}\\
15 & Near-group $(C_3,6)$ &3&6&2&192& $24+12\sqrt3$ & \digits{6110001001}\\
\bottomrule
\end{tabular*}
\par\smallskip
\caption{The fifteen rings. Write $X_0=\one$ and
$X_2^*=X_3$ if $a=2$. The digits give
$t_{ijk}=[X_iX_jX_k:\one]$ in the order
$111,112,113\,|\,122,123,133\,|\,222,223,233,333$.
Recover $N_{ij}^k=t_{ij\,k^*}$ by symmetry and duality.
$D_{10}$ has order ten.
Here $\delta_7,\delta_E$ are the largest roots of
$t^3-27t^2+162t-243$ and
$t^4-45t^3+375t^2-1125t+1125$, respectively.}
\label{tab:models}
\end{table}

\subsection*{Strategy and earlier work}
The dimension block of \cite{SchopierayBlock} and the joint
Fourier estimate of Lemma~\ref{lem:projection} constrain the
character tables before the multiplication rules are known.
We use the estimate first on the sphericalization and then on
a positive model. In degree four this determines the integral
order and its unit trace. In degree three the conductor
criterion in Lemma~\ref{li:pair} excludes an inert prime. For a related comparison
of ordinary and signed characters see \cite[\S\S2--3]{R6}.

For earlier work see Ostrik in ranks
two and three \cite{OstrikRank2,OstrikRank3}, Larson on
non-self-dual rings \cite{Larson}, Dong--Zhang--Dai on graded
categories \cite{DongZhangDai} and Edie-Michell--Izumi--Penneys
on quadratic categories \cite{EIP}. For the based rings in ranks
two and three see \cite{R2,R3}. We use the conventions of \cite{EGNO}.

\section{Two character tables and one estimate}\label{sec:columns}
Let $\mathcal C$ have rank four. Its sphericalization $\mathcal S$
has two lifts of every simple $X$, interchanged by the negative
lift $\varepsilon$ of $\one$ \cite[\S7.21]{EGNO}.
Choose the lift of spherical dimension $e_X>0$.
This choice respects duals, since the two dimensions are opposite
and $e_X^2$ is the positive squared norm of $X$
\cite[Theorem~2.3]{ENO}. Write
\[
 d_X=\FPdim X,\qquad D=\sum d_X^2,\qquad E=\sum e_X^2=\dim\mathcal C.
\]
Put $x=1/D$, $q=1/E$, $K=\Q(D)$ and $k=[K:\Q]$.
The two quotients of $K_0(\mathcal S)$ by $\varepsilon=1,-1$
are the ordinary ring $R=K_0(\mathcal C)$ and the signed ring $T$.
The chosen lifts give bases, with dimension characters $d,e$
respectively. A choice of one lift per simple closed under
duals and simple summands of products gives a spherical
structure on $\mathcal C$,
since forgetting restricts to a tensor equivalence.

Extend $*$ conjugate-linearly. In either ring the basis is
orthonormal for $\tau(ab^*)$, where $\tau$ extracts the unit
coefficient. Thus the complex regular algebra is closed under
adjoints, hence semisimple. Its dimension
four and the presence of a scalar character force commutativity.
This also proves commutativity for $K_0(\mathcal S)$ by splitting
at $\varepsilon$. The four character rows in each quotient are
orthogonal, since multiplication is simultaneously unitarily
diagonalizable. In particular
\begin{equation}\label{eq:trace}
 f_\chi=\sum_X|\chi(X)|^2,\quad
 \tau(b)=\sum_\chi\chi(b)/f_\chi,\quad
 \sum_\chi 1/f_\chi=1 .
\end{equation}
Here $\chi(X^*)=\overline{\chi(X)}$. The formal codegrees $f_\chi$
are totally positive algebraic integers. Indeed character values
are cyclotomic integers \cite[Theorem~8.51]{ENO}.
As $D=f_d$, its orbit has size $k\le4$.

\subsection{Central induction}
Write $F:Z(\mathcal S)\to\mathcal S$ for forgetting and $I$ for
its right adjoint. We use the modular matrix with one label dualized
and $S_{00}=1/(2E)$, where $0$ denotes the tensor unit.
Write $\theta_Y$ for the twist of a central simple $Y$.

\begin{liresult}[Induction {\cite[(5.1) and \S5.7]{LI}}]\label{li:induction}
The codegree of a quotient row $\chi$ in the full
sphericalization ring is $2f_\chi$.
The eight characters label the eight distinct simple summands
$A_\chi$ of $I(\one)$, each occurring once, with $A_e=\one$ and
\begin{equation}\label{eq:induct}
 \theta_{A_\chi}=1,\qquad
 \dim A_\chi=E/f_\chi,\qquad S_{A_\chi,Y}=\chi(FY)/(2f_\chi).
\end{equation}
For $Z(\mathcal C)$ in the pseudo-unitary case use only ordinary
characters, replace $E$ by $D$ and omit the factor two. In particular $D/f_\chi$ is
then an algebraic integer.
\end{liresult}

Call a signed row \emph{complementary} if it lies outside the
Galois orbit of $e$. A sign grading assigns signs to the simples
so that the sign of each summand of a product is the product of
the two signs. A $d$-number is an algebraic integer whose
conjugates are unit multiples of it.

\begin{liresult}[Galois action and descent {\cite[Propositions~5.19--5.20 and their proofs]{LI}}]\label{li:descent}
The quotient codegrees are $d$-numbers in the totally real abelian
field $K$. Both $\Q(d)$ and $\Q(e)$ contain $K$, and their
Galois groups over $K$ embed in the group of sign gradings.
For a cyclotomic automorphism $g$ and $B_g=A_{ge}$ we have
\begin{equation}\label{eq:column}
 \chi(FB_g)=f_\chi/g(f_\chi),\qquad
 E/g(E)\le D/g(D).
\end{equation}
For the class $V$ of $FA_d$ in $T$ we have
\begin{equation}\label{eq:V}
 \tau(V)=1,\qquad
 \rho(V)=f_\rho\,\FPdim(FA_\rho)/D>0
 \quad(\rho\text{ signed}),\qquad e(V)=E/D .
\end{equation}
If every complementary codegree is rational and either $k\le3$
or $D$ is a unit at some prime above two, then $\mathcal C$
has a pseudo-unitary Galois conjugate.
\end{liresult}

In particular, without a nontrivial grading both dimension
characters generate $K$. A quotient $y$ of two nonzero $d$-numbers
is a cyclotomic integer exactly when its norm is integral
and its field is abelian. Indeed
$N(y)/y^{[\Q(y):\Q]}$ is a unit, so an integral norm gives
integrality, and we apply Kronecker--Weber.

\subsection{A Fourier bound}\label{sec:Fourier}
Suppose that both dimension fields equal $K$. Let $\eta$ be a
nontrivial character of $\Gamma=\operatorname{Gal}(K/\Q)$ with
conductor $c$, the least modulus through which its Dirichlet
character factors. For $a\in K$ put $\widehat a=\sum_{g\in\Gamma}
\eta(g)g(a)$ and set
\[
 P=\frac1k\sum_{\chi\ {\rm ordinary}}|\widehat{1/f_\chi}|^2,
 \qquad Q=\frac1k\sum_{\rho\ {\rm signed}}|\widehat{1/f_\rho}|^2.
\]
In particular $P\ge|\widehat x|^2$ and $Q\ge|\widehat q|^2$.
\begin{lemma}[Fourier bounds {\cite[Theorem~6.20]{LI}}]\label{lem:projection}
One has
\[
 c(2P+Q)\le4,\qquad c\max(P,Q)\le\gcd(c,4),\qquad
 \sqrt c\,|\widehat q|+cP\le2 .
\]
Moreover
\[
 \sqrt c\,(2|\widehat x|+|\widehat q|)\le3 .
\]
In a pseudo-unitary model one also has $cP\le1$.
\end{lemma}

The representation underlying
Lemma~\ref{lem:projection} is the unitary congruence representation
of the center \cite[Proposition~2.12]{ENO},
\cite[Theorem~6.7]{NgCong}, with Galois action as in
\cite[(4-4), Theorem~II(ii),(iv)]{DLN}. For the diagonal twist
$\Theta$ our convention gives $S\Theta S=\Theta^{-1}S\Theta^{-1}$.

\section{Spherical descent}\label{sec:sphericality}
Set $\varphi=(1+\sqrt5)/2$.

\begin{lemma}\label{lem:Fib}
If $D=5\varphi^2$ and $d_X\in K$ for every $X$, then
$R$ is the Fibonacci product ring and $\mathcal C$ is spherical
for some choice of pivotal structure.
\end{lemma}
\begin{proof}
Write the three nonunit dimensions as $a_i+b_i\varphi$,
$a_i,b_i\in\Z$. The squared distance of the two orthogonal
Perron conjugates is $5\sum b_i^2=D+D'=15$, where the prime
denotes conjugation. Hence $|b_i|=1$. Perron domination gives
$b_i=1$, $a_i\ge0$. Then $\sum a_i^2=1$, giving dimensions
$\varphi,\varphi,\varphi^2$ for $A,B,Z$. Since $AA^*$ consists
of the unit and a self-dual simple of dimension $\varphi$,
all simples are self-dual. Thus $AB=Z$ by dimensions and
reciprocity gives $A^2=\one+A$, $B^2=\one+B$.
Each lift is self-dual and squaring it is independent of
its sign. Choose for $A,B$ the lifts occurring in their
respective squares, and lift $Z$ by their product.
Commutativity and the two quadratic relations close these
lifts and the unit under products.
\end{proof}

We shall use the index of either order $A=R,T$ in its
normalization, the product of the rings of integers in the
field factors of $A\otimes_{\Z}\Q$.

\begin{liresult}[Index of an order {\cite[Proposition~6.1]{LI}}]\label{li:index}
Let $K_i$ be the field factors, $\mathcal O=\prod_i\mathcal O_{K_i}$,
and let $f_i$ be the codegree of a character representing the
$i$th Galois orbit. For the perfect pairing
$\tau(ab)=\sum_i\Tr_{K_i/\Q}(a_i b_i/f_i)$ one has
\[
  [\mathcal O:A]^2\prod_i|\operatorname{disc}K_i|
       =\prod_i N_{K_i/\Q}(f_i).
\]
\end{liresult}

\begin{theorem}\label{thm:sphericality}
Every rank-four fusion category $\mathcal C$ admits a spherical structure.
It has a pseudo-unitary Galois conjugate unless
\[
 E=5,\qquad D=(15+5\sqrt5)/2,\qquad
 K_0(\mathcal C)\cong K_0(\Fib\boxtimes\Fib).
\]
If $[K:\Q]=4$, then $K=\Q(\zeta_{15})^+$ and the dimension
map identifies the ordinary order with $\mathcal O_K$, with $x=1/D$
determined up to conjugation.
\end{theorem}
\begin{proof}
We have $E\le D$ by Perron domination, with equality precisely
in the pseudo-unitary case. Then the category has a canonical
positive spherical structure \cite[Proposition~8.23]{ENO}.
A rational $D$ gives pseudo-unitarity by
\cite[Proposition~8.24]{ENO}. A nontrivial grading also suffices
up to conjugation. Its components have equal Frobenius--Perron
dimension \cite[Proposition~8.20]{ENO}. A singleton component
forces integral neutral dimensions, as each neutral simple
acts on it by a multiplicity. Thus we need only consider
two rank-two components with Fibonacci neutral ring
\cite{OstrikRank2}. Its generator acts on the exterior by
$\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$
up to order, by the quadratic relation and symmetry.
Equal component dimensions give exterior dimensions $1,\varphi$,
where $\varphi=(1+\sqrt5)/2$. This gives the product of the
Fibonacci and order-two group rings by commutativity.
Tensoring by the invertible shows that $E$ is twice the neutral
intrinsic dimension. This is conjugate to $D$, since a lift of
the Fibonacci generator can be chosen to satisfy $X^2=\one+X$
by taking the sign that occurs in its square.

We may therefore assume there is no nontrivial grading.
By Lemma~\ref{li:descent} both dimension fields equal $K$,
of degree $k>1$.
Conjugate to maximize $E$ and choose the positive lifts
anew. The fusion rules and $D$ are unchanged, and $q=1/E$
is least among its conjugates. Put $\alpha=E/D$, $s=\Tr_K x$, $t=\Tr_K q$.
A pseudo-unitary conjugate supplies a spherical structure
by transporting the structure maps back under an automorphism
of $\C$. By \eqref{eq:column} and \eqref{eq:V}, $\alpha$ is
a totally positive algebraic integer least at this embedding.

\emph{Degree four.}
Here $s=t=1$, and the ordinary and signed dimension maps embed
the rings as orders in $K$. Injectivity makes duality trivial.
Their unit functionals are
$\Tr_K(x\,\cdot)$ and $\Tr_K(q\,\cdot)$. With $\mathfrak d=\operatorname{disc}K$,
Lemma~\ref{li:index} gives
\[
 N(D)=\mathfrak d[\mathcal O_K:R]^2\mid
 N(E)=\mathfrak d[\mathcal O_K:T]^2 ,
\]
since $\alpha$ is integral. For a nontrivial character of conductor
$c$ put $A=\sqrt c|\widehat x|$, $B=\sqrt c|\widehat q|$.
Lemma~\ref{lem:projection} gives $B\le\sqrt{\gcd(c,4)}$
and $2A+B\le3$.

Write $q=q_0\le q_1\le q_2\le q_3$ and let $c_i$ be the
three nontrivial conductors. By conductor--discriminant
$\mathfrak d=\prod_i c_i$ \cite[Theorem~3.11]{Washington}.
Since $x\le q$, Fourier inversion on $(2x+q)/3$ and $q$ gives
\[
 4q_0\ge1-\sum_i c_i^{-1/2},\qquad
 4q_3\le1+\sum_i\sqrt{\gcd(4,c_i)/c_i}.
\]
Also $|2(q+gq)-1|$ for $g\ne1$ is a quadratic Fourier magnitude
if $g^2=1$. Otherwise it is bounded by $\sqrt2$ times
the faithful magnitude, by adding the real and imaginary parts.

In cyclic degree four the conductors are $(d,m,m)$ with $d\mid m$
and $8\mid\phi(m)$, hence $m\ge15$. In biquadratic degree
the conductors are distinct positive fundamental discriminants
whose product is a square. If five occurs they are $(5,d,5d)$
with $5\nmid d$. Otherwise they are at least $8,12,17$
respectively, since $8\cdot12\cdot13$ is not a square.

For even field conductor, $\mathfrak d\ge1600$ and the two sums
above are at most $1/\sqrt5+1/\sqrt8+1/\sqrt{40}<.96$ and
$1+1/\sqrt2<1.72$ respectively. Indeed the first even quadratic
conductors are $8,12,24$, and cyclically $m\ge16$,
even $m\ge20$ if $d=5$. Taking $g\ne1$ with $gq=q_1$ gives
$|2(q_0+q_1)-1|\le1/\sqrt2$.
Thus $q_0>.01$, $q_0+q_1>.14$, $q_3<.68$.
The product of the $q_i$ is at least that of $(1,13,18,68)/100$,
giving $N(E)<6400$. Indeed for increasing positive tuples
of fixed sum the log product is nondecreasing in the partial
sums, with derivatives $1/q_i-1/q_{i+1}$ along the joining segment.

For odd field conductor the sums are at most
$1/\sqrt5+2/\sqrt{15}$ and the pair deviation is at most
$\max(1/\sqrt5,\sqrt{2/15})<1/2$. Thus $q_0>1/120$, $q_0+q_1>1/4$,
$q_3<1/2$. Comparing with $(1,29,30,60)/120$ gives $N(E)<4000$.
Only $(5,15,15)$ is possible. Indeed the next odd quadratic
conductors after five are $13,17,21$, and the only odd $m<29$
with $8\mid\phi(m)$ are $15,17$. At $17$ we would have
$d=17$ and $\mathfrak d=17^3>4000$.

In both cases $N(E)<4\mathfrak d$, so both orders are maximal.
If $\eta$ has even conductor $c$, put $L=K^{\ker\eta}$
and $u=\Tr_{\Q(\zeta_c)/L}(\zeta_c)$. Since $4\mid c$, the
automorphism $1+c/2$ negates $u$ and has character value $-1$
by primitivity. Hence
\[
 \sum_{g\in\operatorname{Gal}(L/\Q)}\eta(g)\tau(g u)
 =\overline{\widehat x}\sum_g\eta(g)g u\in2\Z[i].
\]
Here we expanded $\tau(g u)=\Tr_K(xg u)$, an integer since
$R=\mathcal O_K$, and paired equal opposite terms. The
Gauss sum on the right has modulus $\sqrt c$ by Parseval, since
the additive transform of a primitive character vanishes on
nonunits and has constant modulus on units. As $2A+B\le3$,
the displayed sum must vanish.
Thus every even-conductor Fourier coefficient of $x$ vanishes.
Since $K=\Q(x)$, Fourier inversion forces odd field conductor.

Thus $K=\Q(\zeta_{15})^+$. For
$u_j=\zeta_{15}^{2^j}+\zeta_{15}^{-2^j}$, $j\bmod4$,
we have $\Tr_K u_0=1$ and
$(\Tr_K(u_0u_j))_j=(9,-1,-6,-1)$. The Fourier magnitudes
are therefore $1,\sqrt5,\sqrt{15},\sqrt{15}$ in conductor order.
The four integers $\tau(u_j)$ sum to one and their Fourier
coefficients have modulus at most one, by the same trace expansion
and the odd-conductor bounds. They therefore form a coordinate
vector by Parseval. The Fourier coefficients of $(u_j)$ are nonzero,
so this determines $x$ up to conjugation.

As $N(D)=1125$ is odd and there is no complementary signed
row, Lemma~\ref{li:descent} gives a pseudo-unitary
conjugate. Thus $D=E$ by maximality.

\emph{Degrees two and three.}
Suppose $\alpha<1$. As $E$ was maximized, there is no
pseudo-unitary conjugate. Lemma~\ref{li:descent}
forces an irrational codegree outside the signed dimension
orbit. It has a distinct conjugate, so $k=2$.

\emph{The exceptional pair.}
The two other signed codegrees are $H>H'$,
where primes denote conjugation. These rows are exchanged by
conjugation and defined over $K$, as they are the only two
remaining. Put $c=\operatorname{disc}K$,
$\delta=q'-q$, $\Delta=x'-x$ and $\beta=\alpha'-\alpha\ge\sqrt c$.
Write $u=H/H'$, a totally positive unit, $n=u+u^{-1}$
and $\lambda=(n-2)/(n+2)$. Since $\Tr_K\alpha\ge3$,
\[
 2s=t\Tr_K\alpha+\beta\delta>2t,\qquad
 2\Delta=t\beta+\delta\Tr_K\alpha.
\]
Let $\xi$ be the value of $V$ on the $H$-row. This pair contributes
$1-s$ to $\tau(V)$, so $1/H=(1-t)/(1+u)$ gives
\[
 0<\Tr_K\big(\xi/(1+u)\big)=(1-s)/(1-t)<1 .
\]
Consequently $n+2\nmid c$. Otherwise $y=\sqrt c\,\xi/(1+u)$
is integral, since $c/(1+u)^2=cu^{-1}/(n+2)$.
Then $(y-y')/\sqrt c$ is an integer equal to the trace above. This excludes $n=3,4,5,6$,
whose respective field discriminants are $5,12,21,8$.

Since $(1/H'-1/H)^2=\lambda(1-t)^2$, the Fourier bounds give
\[
 \frac4c\ge 2\Delta^2+\delta^2+\lambda(1-t)^2
 \ge ct^2/2+\lambda(1-t)^2\ge\frac{c\lambda}{c+2\lambda}.
\]
If $c\ge8$, then $\lambda\le4c/(c^2-8)\le4/7$ forces
$n=7$, which itself gives $c=5$. Thus $c=5$.
The signed bound $\lambda(1-t)^2\le1/5$ and $\lambda\ge5/9$
give $t\ge2/5$. The ordinary bound $P\le1/5$ now gives
\[
  2/\sqrt5\ \ge\ 2\Delta=t\beta+\delta\Tr_K\alpha
                  \ \ge\ (2/5)\sqrt5 .
\]
Equality forces $\delta=0$, $t=2/5$ and $\beta=\sqrt5$.
Thus $E=5$. Write $\alpha=(a-\sqrt5)/2$. Its trace $a$ is
odd since $(a^2-5)/4$ is integral. Now $0<\alpha<1$ gives
$a=3$, so $D=5\varphi^2$.
Apply Lemma~\ref{lem:Fib}.
\end{proof}

\begin{corollary}\label{cor:pu-model}
Every categorifiable rank-four fusion ring has a pseudo-unitary
realization.
\end{corollary}
\begin{proof}
Galois conjugation preserves the ring. In the exceptional case
use the positive Fibonacci product. The exception occurs for
the product of Fibonacci with its Yang--Lee conjugate, of intrinsic
dimension five.
\end{proof}

\section{Rings with nontrivial invertibles}\label{sec:lines}
We can now work throughout with a pseudo-unitary model.
If $D$ is irrational we may use $cP\le1$ from
Lemma~\ref{lem:projection}, setting aside the graded Fibonacci
product already found. For a simple $X$ the induction formulas in
the positive center give
\begin{equation}\label{eq:moments}
 FI(X)=\bigoplus_Y YXY^*,\qquad
 \sum_A [FA:X]\,d_A\,\theta_A^j
 =D\begin{cases} d_X&j=0,\\ \nu_j(X)&j\ge1.\end{cases}
\end{equation}
Here $A$ runs over central simples, $[\,\cdot:X]$ denotes
multiplicity and $\nu_j$ is the trace of cyclic rotation on
$\operatorname{Hom}(\one,X^j)$ \cite[Proposition~2.4]{OstrikRank3},
\cite[Theorem~4.1]{NgSchauenburg}.
In particular $\nu_1(X)=0$ for $X\ne\one$, while $\nu_2(X)$ is
$\pm1$ for self-dual $X$ and zero otherwise. All twists have
modulus one.

Let $G$ be the group of invertible simples. At order four we
get the two group rings. We treat the other actions in turn.

\subsection{Three invertibles}
For the remaining simple $X$ of dimension $d$,
\[
 X^2=\sum_{g\in G}g+mX,\qquad d^2=3+md,\qquad D=6+md.
\]
An integral $d$ gives $d=3$, $m=2$. Set aside $m=0$.
Otherwise for irrational $d$ the two nontrivial characters of
$G$ extend by zero on $X$, both with codegree three.
By Lemma~\ref{li:induction}, $D/3$ is integral, so $9\mid DD'=3(m^2+12)$, giving $3\mid m$.
Here and below primes denote quadratic conjugation and
$c=\operatorname{disc}K$. Since $c(x-x')^2\le1$,
\[
                     cm^2\le9(m^2+12).
\]
For $m\ge9$ this leaves $c=5,8$. But $m^2+12$ cannot be
five times a square modulo five or twice a square modulo nine.
This leaves $m=3,6$.

\subsection{Two invertibles acting transitively}
Write $G=\{\one,g\}$, $Y=gX$, $d=d_X=d_Y$. Then
\[
 X^2=g^i+aX+bY,\quad d^2=1+md,\quad m=a+b>0,\quad D=4+2md.
\]
Here $i=0$ if $X$ is self-dual. Otherwise $i=1$ and $a=b$
by duality. As before $cm^2\le4(m^2+4)$, hence $m=1,2,4$
since $c\ge5$ and $m=3$ gives $c=13$. At one, exchanging $X,Y$ gives
the Fibonacci product with the pointed ring of order two.
At two and four equality holds, so the other codegrees are
rational. In the self-dual case the remaining rows send $g$ to
$-1$ and $X$ to the roots $t$ of $t^2=1+(a-b)t$,
with codegrees $2(1+t^2)$. Hence $a=b$ in this case too.

\emph{The second indicators.}
For $m=2,4$ we determine $\nu_T=\nu_2(T)$ on every simple.
This will also exclude $i=1$, $a=b=2$, called $S(2)$ in
\cite{EIP} and corresponding to the parameter $c=2$ in
\cite[Theorem~1.1(6)]{Larson}.
Let $P$ be the central unit, $A=A_{d'}$ and
$\Delta=x'-x=m/(2\sqrt{m^2+4})$. For each central simple $W$ put
\[
 s_W=S_{P,W},\qquad t_W=S_{A,W}=s_W',\qquad r_W=(s_W-t_W)^2/2 .
\]
The $r_W$ are nonnegative rational numbers of sum one by
orthogonality. Since $S_{P,P}=S_{A,A}=x$ and $S_{P,A}=x'$,
the labels $P,A$ contribute mass $\Delta^2$ at twist one.
By $S\Theta S=\Theta^{-1}S\Theta^{-1}$ the first moment
$\sum_W r_W\theta_W$ equals $-\Delta$. We claim that
\[
 M=\sum_W r_W\theta_W^2
   =\Delta\left(\frac{2(\nu_X+\nu_Y)}m-1-\nu_g\right).
\]
Indeed $x+x'=1/2$ and $xd=-x'd'=\Delta/m$, so
$s_W+t_W=([FW:\one]+[FW:g])/2$.
For $T=\one,g$, all twists in $I(T)$ have square $\nu_T$
by equality in the triangle inequality in \eqref{eq:moments}.
The sum of $s_W$ with multiplicities $[FW:T]$ is one,
and so is the sum of $t_W$ by conjugation.
Thus $\sum_W(s_W^2-t_W^2)\theta_W^2=0$. It follows that
\[
 M=\sum_Ws_W(s_W-t_W)\theta_W^2
   =(x-x')(1+\nu_g)+(xd-x'd')(\nu_X+\nu_Y)
\]
by \eqref{eq:moments}.

Remove $P,A$ and apply Cauchy's inequality to the real parts
of the remaining twists. Since $\Re(z^2)=2(\Re z)^2-1$ on
the unit circle,
\[
 M\ge2\Delta^2-1+2\frac{(\Delta+\Delta^2)^2}{1-\Delta^2}
   =\frac{4\Delta^2}{1-\Delta}-1 .
\]
At $m=4$ the lower bound is $\Delta=1/\sqrt5$, also the
maximum in the formula for $M$. Thus $\nu_g=-1$ and
$\nu_X=\nu_Y=1$, excluding the dual pair.

At $m=2$ the lower bound is $(\sqrt2-3)/7$.
An automorphism reversing $\sqrt2$ preserves the weights
and sends the moments to $\Delta,-M$. The same argument gives
$M\le1-4\Delta^2/(1+\Delta)=(3+\sqrt2)/7$.
As $\nu_X,\nu_Y$ are either both zero or both signs, $M$ is an
integral multiple of $1/\sqrt2$ and must vanish.
In the dual case this gives $\nu_g=-1$.
In the self-dual case $XX^*=\one+X+Y$ has a symmetric
self-duality $j_X\otimes1_{X^*}$, since $j_X^*j_{X^*}=1$
for the pivotal structure $j$. Its multiplicity-one summands
$X,Y$ inherit symmetric self-dualities, so $\nu_X=\nu_Y=1$
and $\nu_g=1$.

These signs also hold before Galois conjugation. Indeed $XX^*$
contains $X,Y$ and $XY^*$ contains $g$. Thus the identity has
no nontrivial tensor automorphism, so the pivotal structure is
unique. Transport preserves its integer indicators.

\subsection{Two invertibles fixing both noninvertibles}
Here $gX=X$, $gY=Y$. The character $\rho=(1,-1,0,0)$
has codegree two. We show first that $p=d_X$ and $r=d_Y$
are even integers. Write $I(\one)=\one+A_\rho+A+B$.
By \eqref{eq:moments} and adjunction
\[
 \langle I(g),I(g)\rangle=4,\qquad
 \langle I(g),I(\one)\rangle=\operatorname{Tr}(g\cdot)=2 .
\]
The first two twist moments of $I(g)$ are $0,\pm D$.
The central unit is absent by adjunction.
Since twist one occurs, equality in the triangle inequality
forces all twists to be $\pm1$, each carrying weight $D/2$.
The overlap with $I(\one)$ is two. Thus $A_\rho$ cannot occur,
since one copy fills the entire positive weight $D/2$. A doubled
summand would exhaust the squared norm, leaving no negative weight.
Thus $A,B$ occur once each, with dimensions $u\ge v$ satisfying
$u+v=D/2-1$.

Consequently $\rho(FA)=\rho(FB)=0$, $\rho(FA_\rho)=1$.
By symmetry of $S$, the character values of $FA_\rho$ are
zero on the rows of $A,B$, one at $\rho$ and $D/2$ at $d$.
Inverting by \eqref{eq:trace} yields
\[
 FA_\rho=\one+(pX+rY)/2 .
\]
This proves the integrality assertion. The missing twist-one weight
$D/2-u-v=1$ comes from an invertible over $g$.
The final summand $W$ of $I(g)$ has twist $-1$ and dimension $D/2$. Since
$FI(g)-FI(\one)=2(g-\one)$ we get $FW=g+(pX+rY)/2$.
For $Z=X,Y$, the weight with squared twist one in $I(Z)$
is at most $D(d_Z+1)/2$ by its second indicator. The two
terms $A_\rho,W$ already contribute $Dd_Z/2$, so
\[
                  u[FA:Z]+v[FB:Z]\le D/2 .
\]

Now $D=2+p^2+r^2\equiv2\bmod4$. If $D>10$ then $D\ge22$.
The dimensions $u,v$ are integers by restriction, so the
rational codegrees $D/u,D/v$ are integers too. Thus
$2<D/u\le4D/(D-2)<5$ gives $D/u=3$ since $4\nmid D$. Hence
$D/v=6+36/(D-6)$ is integral, forcing $D=42$
and $\{p,r\}=\{2,6\}$. But $u=14$ forces both multiplicities
in $FA$ to be at most one, so $14\le2+2+6$, impossible.
Thus $p=r=2$. If $X^*=Y$ then $XY=\one+g+a(X+Y)$
has impossible dimension. For self-dual $X,Y$, each square
contains $\one+g$ and just one noninvertible. By reciprocity
$XY$ contains at most one of each, hence both. This gives
$X^2=\one+g+Y$, $Y^2=\one+g+X$, the dihedral ring.

\section{Trivial group of invertibles}\label{sec:perfect}
Assume $G=\{\one\}$. Every other simple has dimension at least
$\varphi=(1+\sqrt5)/2$, by considering $XX^*$ for one of least
dimension. No codegree is two. Indeed it would be unique by
\eqref{eq:trace}, giving a rational row with just one nonzero
nonunit entry $\pm1$, impossible by orthogonality to $d$.
Likewise no rational row has codegree five, since its sole
nonzero nonunit entry would be $\pm2$.

If $D$ is rational all codegrees are integers by
Lemma~\ref{li:descent}. The three other reciprocals sum to less
than one and hence at most $1/3+1/3+1/4$. Thus $D\le12$.
Without a grading the dimensions are integers, so $D\ge13$.
With a nontrivial grading the neutral component must have
rank three, since the other possibilities in the descent proof
give invertibles. Its dimensions are integral, so $D\ge2(1+4+4)$.
This disposes of degree one. Henceforth there is no nontrivial
grading, and all $d_X$ lie in $K$.

\subsection{Degree two}\label{sec:perfect-quadratic}
Let $c=\operatorname{disc}K$ and $\delta_J=1/J'-1/J$.
Write $d_X=(a_X+b_X\sqrt c)/2$ with $a_X,b_X\in\Z$.
By the squared lengths of the sum and difference of the two
orthogonal dimension rows,
\begin{equation}\label{eq:distance}
            D+D'=\sum_X a_X^2=c\sum_X b_X^2 .
\end{equation}

\emph{Two irrational pairs.}
Suppose that the other codegrees are $H,H'$ irrational.
Here the two pairs may coincide. For $J=D,H$ put
\[
 T_J=J+J',\qquad s_J=T_J/(JJ'),\qquad
 u_J=T_Js_J=2+J/J'+J'/J.
\]
Since $J/J'$ is a unit by \eqref{eq:column}, $u_J$ is
an integer at least five and $u_J(u_J-4)=c v_J^2$ for some
nonzero integer $v_J$, by subtracting the two conjugate units.
We have $s_D+s_H=1$ and
\[
 \delta_D^2+\delta_H^2=
 \sum_{J=D,H}(1-4/u_J)s_J^2\le1/c.
\]
Since $s_D^2+s_H^2\ge1/2$, if $c\ne5$ then both $u_J\ge6$,
giving at least $1/6>1/c$.
At $c=5$ neither $u_J$ is six. At least one is five, since
otherwise both are at least seven, giving at least $3/14>1/5$.
For that pair $s_J=1/j$ with $j=T_J/5\in\Z_{\ge2}$,
since $T_J^2=5JJ'$. The other $u$ is $5l^2$, since
$u_Du_H$ is a square. Indeed $DD'HH'$ is a square, trivially
for coincident pairs. Otherwise their distinct codegrees put all four rows in $K$,
and conjugation exchanges two pairs, fixing the determinant
of the character table whose square is $DD'HH'$.
If $l\ge2$, the other mass is at least $1/2$ and its summand
alone is at least $(4/5)(1/2)^2=1/5$. Hence both integers
are five, the two reciprocal masses must both be $1/2$,
and $D=5+\sqrt5$ is below $1+3\varphi^2$.

\emph{Two rational codegrees.}
The remaining rows are Galois-stable as a pair.
Write their codegrees as $f\le g$. Since $g$ divides $D$, we have $g^2\mid DD'$ and
\[
 (1-1/f-1/g)^2=(x+x')^2=\delta_D^2+4/(DD')
        \le1/c+4/(DD')\le1/c+4/g^2 .
\]
If $g\ge6$ the left side is at least $1/4$, so $c=5$
and $DD'\le80$. Then $6\le g\le8$, whereas
$5\mid DD'$ by \eqref{eq:distance} and
$4DD'=(D+D')^2-(D-D')^2$. This forces $5g^2\le DD'$. Thus $g\le5$. Distinct codegrees give integral
rows. Rows of codegrees three and four cannot be orthogonal by
parity.

It remains that $f=g\in\{3,4,5\}$. At five the inequality $9/25\le1/c+4/g^2$
forces equality, so $c=5$, $DD'=25$ and $D+D'=15$. Thus $D=5\varphi^2$, treated
in Lemma~\ref{lem:Fib}. At three and four both rows are rational.
Indeed a nonreal pair requires a dual pair of simples and a row
$(1,t,z,\bar z)$ with $t,u=z+\bar z$ integers by Galois invariance.
Neither integer vanishes by Perron orthogonality. Orthogonality
to the conjugate gives $f=2+2t^2+u^2\ge5$. For a real irrational
pair the squared distance $2f$ is divisible by the real quadratic
field discriminant, leaving only eight at $f=4$.
Then the difference has support one, again impossible by
Perron orthogonality. At four the two sign rows agree in exactly
two places including the unit. Their sum forces a nonunit of
dimension one.

At three each row has two nonzero nonunit entries, necessarily
opposite signs. Their supports differ and the signs at the common
nonunit are opposite. Hence in increasing order $X,Y,Z$ the rows
are $(1,1,-1,0),(1,0,1,-1)$, and the dimensions are
$y-1,y,y+1$. Orthogonality gives $yy'=-1$, so
$y^2=1+ny$ with $n\in\Z_{>0}$. Evaluating $X^2$ on the two
rows gives
\[
         X^2=1+bX+bY+(b+1)Z,\qquad n=3b+3
\]
by dimensions. Now $D=3(2+ny)$, so
$c n^2\le9(n^2+4)$ by the conductor bound. Thus $c\le13$
and $n^2+4$ is $c$ times a square. Reduction modulo three gives
$c\equiv1\bmod3$, leaving $c=13$ and $n=3$.
Now $X^2=1+Z$. By reciprocity $XY$ omits $X$ and $XZ$
contains it once. The same rows give $XY=Y+Z$, $XZ=X+Y+Z$.
Since $Z=X^2-1$ and $Y=XZ-X-Z$, these determine all products.
They give $\mathcal H_1$ in the notation $(X,Y,Z)=(\mu,\eta,\nu)$
of \cite[Table~2]{GrossmanSnyder}, where the nonunit columns
are ordered $\nu,\eta,\mu$.

\subsection{Degree three}\label{sec:cubic}
The three Perron conjugates leave just one row $\lambda$, which
is rational. Thus all rows are real and all simples self-dual.
Write $f=f_\lambda$, $C$ for the conductor of the cyclic cubic
field $K$, and $h=[\mathcal O_K:B]$ for the index of the image
$B$ of the dimension map. Here $C$ is odd and at least seven,
since a character of order three is trivial on the $2$-part
and the first possible odd moduli are $7,9$. Set
\[
 z=D/f,\qquad A=\Tr_K z,\qquad M=N(z),\qquad s=f-1 .
\]
By \eqref{eq:trace} and \eqref{eq:induct}, $z$ is integral and
$\Tr_K(1/z)=s$. Moreover
\begin{equation}\label{eq:cubicindex}
              M=(Ch/f)^2,\qquad M\mid A^3.
\end{equation}
Indeed $R$ embeds by $(d,\lambda)$ into
$\mathcal O_K\times\Z$. The kernel of the first projection maps
onto $f\Z$ in the second, since it is spanned over $\Z$ by
the primitive vector $\sum_X\lambda(X)X$. Thus the index
is $fh$. Lemma~\ref{li:index} and conductor--discriminant give
$fN(D)=(fh)^2 C^2$.
Finally $A/z$ is integral by \eqref{eq:column}.

For the three conjugates $z,z',z''$ we have
\begin{equation}\label{eq:cubic-interval}
 \frac{s^2-f^2/C}{3}\le\frac AM
                  <\frac{s^2}4+\frac4{sM}.
\end{equation}
Indeed the squared Fourier modulus for $1/z$ equals
$s^2-3A/M\le f^2/C$. Since $1/z'+1/z''<s$ we have
$z'z''>4/s^2$, so
\[
       A-s^2M/4=z-\frac{(sz-2)^2}{4z}z'z''<4/s.
\]
Thus $s^2/12-f^2/(3C)<4/(sM)$. For $f\ge7$ the left side
is at least $2/3$, impossible. At $f=6$ it is at least $31/84$,
whereas $M\ge4$ by \eqref{eq:cubicindex}. Since $f=2,5$ were
excluded, we need only consider $f=4,3$.

\paragraph{Codegree four}
Here write $P_0=\sum_\chi f_\chi^{-2}$ for the weight contributed
by the induced unit at twist one, using \eqref{eq:induct}. Put $M_2=x\sum_X d_X\nu_2(X)$,
the second twist moment for masses $(d_A/D)^2$ on the central
simples $A$ by \eqref{eq:moments}.

\begin{liresult}[Twist variance {\cite[Proposition~6.22]{LI}}]\label{li:variance}
For a positive spherical model one has
\[
  2(1-x)^2\le(1-P_0)(3+M_2-4x).
\]
\end{liresult}

For $f=4$, \eqref{eq:cubicindex} gives $M=C^2 l^2$ with $l=h/4$
integral since $C$ is odd. For $C\ge9$ the bound
$s^2/12-f^2/(3C)<4/(sM)$ fails already at $C=9$, $M=81$. Hence $C=7$.
If $l=1$, \eqref{eq:cubic-interval} gives $105<A<112$,
contrary to $7\mid A$. Thus $M\ge196$ and $A\ge47M/21$.
Since $z\ge A/3$, we have
$z'+z''=(3-1/z)M/z<9M/A<5$. Hence
$D=4z>4(A-5)>1728$.

By Cauchy's inequality, $M_2\le x+\sqrt{3x(1-x)}$ and
$P_0\ge1/16+(3/4-x)^2/2$. Thus Lemma~\ref{li:variance} and
$x<1/1728$ give
\[
 2(1-x)^2\le(1-P_0)(3+M_2-4x)
 <(21/32+3x/4)(3+1/24)<2(1-x)^2 .
\]
For the last inequality the gap is still $203/746496$
at $x=1/1728$.

\paragraph{Codegree three}
Fix a prime above $p$ in a Galois splitting field. Rows lie
in the same block if their values agree modulo this prime.
Inertia acts trivially on the residue field. A lift of Frobenius
acts there by $u\mapsto u^p$, so it preserves the block of a
rational row and permutes its inertia orbits.

\begin{liresult}[A rational row {\cite[Lemma~6.2]{LI}}]\label{li:pair}
In a commutative fusion ring a rational row whose codegree
is divisible by $p$ but not by $p^2$ shares its block with
exactly one other inertia orbit.
\end{liresult}

At $f=3$ we have $A-M<2$ by \eqref{eq:cubic-interval}. Equality $A-M=1$ would give a root one of
$t^3-At^2+2Mt-M$, impossible. Thus $A\le M$ and $C\le9$
by \eqref{eq:cubic-interval}.
The rational character is $\lambda=(1,1,-1,0)$ by its
squared length and Perron orthogonality. Write the dimensions
as $1,a,a+1,b$. At conductor seven, three is inert in
$K=\Q(\zeta_7)^+$ since $3$ has order three modulo signs.
The rational row of codegree three must share its block at
three with exactly one other inertia orbit by
Lemma~\ref{li:pair}. But the remaining three rows form three
singleton inertia orbits cycled by Frobenius. None can be the
unique partner of a rational row.

At conductor nine $A=M=9h^2$. The discriminant
$M^2(4M-27)$ of the cubic is a square by cyclicity.
Thus $4h^2-3$ is a square, forcing $h=1$.
For the three nonunits $X,Y,Z$ of dimensions
$a,a+1,b$, evaluation on $\lambda$ gives the symmetric
coefficients
\[
\begin{array}{c|cccccccccc}
ijk&XXX&XXY&XYY&YYY&XXZ&XYZ&YYZ&XZZ&YZZ&ZZZ\\\hline
N_{ij}^k&r&r&r+1&r+1&j&j&j&m&m+1&p .
\end{array}
\]
Here $j>0$ since the dimensions span $K$ and
$a^2=1+r(2a+1)+jb$. Indeed if $j=0$, $a$ would be
rational. Summing the squares of entries of the symmetric
fusion matrices $N_i$ gives the sum of all codegrees, so
\[
 30=3A+3=\sum_i\Tr(N_i^2)
   =10+4(r^2+(r+1)^2)+12j^2+3(m^2+(m+1)^2)+p^2.
\]
Thus $r=m=0$ and $j=p=1$. This is
$\operatorname{Ad}(\mathrm{SU}(2)_7)$ in the order of
labels $0,6,4,2$.

\subsection{Degree four}\label{sec:high}
All characters are real, and hence all simples self-dual.
We recover the simple classes from the integral order with
the pairing $\tau(ab)$. Indeed an integral orthonormal basis
is unique up to signs and permutation.
In the notation of the quartic descent we have the full order
$\mathcal O_K$ with $\tau(b)=\Tr(xb)$ in $K=\Q(\zeta_{15})^+$.
Put $u_j=\zeta_{15}^{2^j}+\zeta_{15}^{-2^j}$. Conjugating the
identification if necessary, take $\tau(u_j)=\delta_{j3}$
for $0\le j<4$. Then
\[
 \phi=u_0+u_2,\quad a=1-u_3,\quad
 \phi a=a+u_0,\qquad \phi^2=1+\phi,\quad a^2=1+a+\phi a .
\]
These identities follow by multiplying roots of unity. The three
elements $\phi,a,\phi a$ have trace $\tau$ zero, and their squares
and pairwise products show that $1,\phi,a,\phi a$ are orthonormal.
The two square rules force all signs positive by nonnegativity.
This gives the even part of $E_8$.

\section{Realizations and conclusion}\label{sec:models}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
We match the preceding products with unitary constructions.
The pointed and representation categories give rows 1, 2,
5 and 10. Write $\mathrm{PSU}(2)_k$ for the even part of the
unitary category $\mathrm{SU}(2)_k$ \cite[\S2]{EvansJones}.
At $k=3$ this gives $\Fib$, whose products give rows 4 and 6.
At $k=6,7$ the truncated Clebsch--Gordan rules give rows 7 and 9
\cite[\S3.4]{LPR}. Rows 7, 8 and 12 correspond respectively
to $(i,a,b)=(0,1,1),(1,1,1),(0,2,2)$ in the transitive case
of Section~\ref{sec:lines}. For the latter two use the
subfactors $S'$ and $2D2$ \cite[Theorem~1]{LMP},
\cite[Theorem~1.1]{MorrisonPenneys}, \cite[Theorems~3.1 and~4.1]{EIP}.
For row 11 see \cite{AsaedaHaagerup,GrossmanSnyder}.
Row 14 has the displayed rules for the even part of $E_8$
\cite[Theorem~3.1]{IzumiE8}, \cite[\S3.3]{EvansJones}.

The remaining near-group rows have parameters $0,3,6$.
For row 3 take the bicharacter $(u,v)\mapsto\exp(2\pi iuv/3)$
and scalar $1/\sqrt3$ in \cite{TambaraYamagami}. The associators
are unitary since their matrices are permutations with phases
or the normalized Fourier matrix up to conjugation.
For row 13 use \cite[Theorem~9.1 and Example~9.4]{IzumiNear}. For clarity we spell out existence for
row 15 \cite[Theorem~10.19 and Remark~10.21]{IzumiNear}.
Fix one chiral system of
$\mathrm{SU}(3)_9\subset (E_6)_1$. The images under
$\alpha$-induction of $(2,1),(3,0),(3,3)$ are the same
simple $X$, and $(4,2)$ maps to $2X+g+g^2$, where the
marked sectors form $\langle g\rangle=C_3$
\cite[\S6.4, example $\mathcal E^{(12)}$, pp.~49--50 of the preprint]{BE}.
The labels here are row lengths. By multiplicativity
\cite[Theorem~4.2]{BE1}, induction applies to the
adjoint square $8^2=1+2\cdot8+10+\overline{10}+27$.
This gives $X^2=\one+g+g^2+6X$, so $X$ is self-dual
and $gX=X$ by reciprocity. Their additive span is
closed under products and duals and forms a unitary fusion category
of finite-index endomorphisms of a factor. This is the observation of Liu
and Snyder recorded in \cite[before Definition~10.1]{Liu}.

The products give the entries of Table~\ref{tab:models}
by substitution. For example $b$ for a near-group ring on
$C_3$ is $3\cdot4^2+(6+m)^2$. In rows 9 and 14 the
operator $\sum_X N_X N_X^{\mathsf t}$ has eigenvalues
$f_\chi$ by \eqref{eq:trace}. Its characteristic polynomial
is the cubic in the caption times $t-3$ in row 9, and
the displayed quartic in row 14. The largest eigenvalue
is $D$ by Perron domination. Both roots are less than $36$
by translation by $36$. The distinct pairs $(a,b)$ and the
two maxima now give the theorem.
\end{proof}

The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank4.json}{model tables} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank4/Rank4_Classification/verify.py}{optional checks} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank4/Rank4_Classification/census/census.cpp}{census replay} are on GitHub.

\subsection*{Acknowledgments}
S.~Palcoux acknowledges support from the National Natural Science
Foundation of China (Grant~12471031) and A.~Plessis from the Beijing
Municipal Natural Science Foundation (IS25018).

\end{document}